\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,booktabs,adjustbox}
\usepackage{amsthm}
\usepackage{mathrsfs}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Gravitational Geons in Asymptotically Flat Vacuum: Confinement, Lifetime, and Two Fates},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\RePart}{Re}

\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\Ein}{Ein}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Op}{Op}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}

\begin{document}

\title{Gravitational Geons in Asymptotically Flat Vacuum: Confinement, Lifetime, and Two Fates}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 3 January 2027 (first edition v1.0.0, 2 January 2027, \href{https://doi.org/10.5281/zenodo.25897675}{DOI 10.5281/zenodo.25897675})}

\begin{abstract}
Can pure gravitational waves in asymptotically flat four-dimensional vacuum confine themselves for arbitrarily many light crossings, and what determines their lifetime and ultimate fate? For smooth, complete, one-ended vacuum Cauchy data on $\mathbb{R}^3$ of fixed ADM mass $M>0$---flat near the center and exactly Schwarzschild outside a fixed annulus inside $3M$---we construct wave shells with two different fates. For small transverse directional redistributions resolved by the carrier and sharing the same mass, shell scale, carrier wavelength $h=1/N$, and initial angular moments through any prescribed finite order $l\ge 2$, two distinct data with complete pasts evolve to opposite futures: complete dispersion to regular timelike infinity radiating exactly $M$, versus trapped-surface and event-horizon formation. A signed initial directional reading $\widehat{B}_\pm$ predicts the outcome; at observing radius $R=6M$, first failure occurs at proper time $\mathcal{L}_h/M=C_\epsilon\log(1/|\widehat{B}_\pm|)+O(1)$, with thin-shell limit $C_\epsilon\to 9\sqrt{3}/4$, while a collective mode reaches a fixed small amplitude with early radiation below $M|\widehat{B}_\pm|^2$. Choosing $h$ after a prescribed duration yields arbitrarily many crossings and local $L^p$ weak approximation of a static Einstein--Vlasov shell; freezing a qualifying draw guarantees survival to $\tau_h=M(c_0-h^\alpha)\sqrt{\log^{\circ 7}(1/h)}$ with explicit perturbation thresholds. The tuned finite-wavelength case remains open.
\end{abstract}
\maketitle

\section{Introduction: The Geon Question, Operational Experiment, and Main Theorems}\label{sec:intro}

Can a localized packet of pure gravitational waves in asymptotically flat four-dimensional vacuum hold itself together by its own gravitational attraction for arbitrarily many light crossings, and when confinement eventually breaks down, what determines both the lifetime and the global geometric outcome? A single high-frequency wave can follow a bound null orbit in the geometry generated by the remaining waves, yet a collective radial shift of the whole layer alters that geometry. All occupied rays of a static equilibrium may therefore lie deep inside a potential well even while the self-gravitating shell is dynamically unstable. Equally, retaining almost all initial mass inside a distant sphere does not distinguish a confined wave shell from a black hole, and a long coordinate time can merely reflect gravitational redshift along a single transit.

We answer both questions for smooth, complete, one-ended vacuum Cauchy data on $\mathbb{R}^3$ with fixed ADM four-momentum $(M,0,0,0)$, $M>0$, flat in the core and exactly constant-time Schwarzschild outside a fixed annulus in $r<3M$, evolving under $\Ric(\widehat{g})=0$ with no later injection. Our headline result (Theorem~\ref{thm:resolved}) follows a resolved family of small directional redistributions from long confinement through departure to a global geometric decision: at common mass, shell scale, and dyadic carrier wavelength $h=1/N$, two distinct smooth data whose initial angular moments agree through any prescribed finite order $l\ge 2$ evolve on their respective vacuum developments to opposite fates---complete dispersion radiating total Bondi energy $M$, versus future trapping and event-horizon formation---predicted by a single signed initial directional reading $\widehat{B}_\pm$, with first-failure proper time at $R=6M$ scaling as $M C_\epsilon\log(1/|\widehat{B}_\pm|)+O(1)$ ($C_\epsilon\to 9\sqrt{3}/4$ for thin shells) and early radiation bounded below $M|\widehat{B}_\pm|^2$. Alongside this lifetime law, we preserve the two confinement theorems and their explicit perturbation-cost bounds (Theorems~\ref{thm:prescribed} and~\ref{thm:frozen}), keeping explicit the order of small parameters: thickness $\epsilon>0$ and moment order $l$ are fixed first, next a transverse launch amplitude $\beta=|B_\pm|>0$, and only then a carrier scale $h$ fine enough to resolve the selected histories. No single fixed finite-wavelength wave is asserted to survive for an arbitrary duration, and permanent binding or the fate of a finely tuned finite-wavelength shell remains open.

Formal high-frequency gravitational geon equilibria go back to Brill and Hartle and were sharpened by Anderson and Brill~\cite[pp.~1--2, 11, Eqs.~(24)--(26)]{AB}. In the kinetic setting, exact smooth static spherically symmetric massless Einstein--Vlasov photon shells on a detached inner branch were constructed by Andr\'easson, Fajman, and Thaller~\cite[Theorem~3.2, Eqs.~(4.60)--(4.67)]{AFT} and classified by Gundlach~\cite[Eqs.~(82)--(94)]{G}, motivating Huneau and Luk's long-time weak vacuum approximation question~\cite[Section~8.9.3, pp.~29--30]{HL}. On the vacuum realization side, Touati~\cite[Theorem~1.3]{T} realized null dusts with finitely many regular optical phases, and Wen~\cite[Theorem~1]{W} proved local vacuum realization of smooth massless Einstein--Vlasov metrics; both leave open long-time propagation through caustics. We combine the caustic-tolerant conformal vacuum realization of~\cite[Theorem~A, Sections~32--37]{III} with the hyperboloidal bend, regular vertex, and causal-arrival geometry of~\cite[Zc2.6, Zc3.1--Zc3.3, Lemma~11.4, Zc6.1--Zc6.3, Lemma~12.3, Proposition~12.4, Ga3.1--Ga3.4]{I} and maximal development embedding of Sbierski~\cite[Theorems~2.6--2.8]{S}, adding a variational thin-shell radial spectrum, a canonical affine saddle analysis, compact conformal completion with Bondi news transfer via Grant, Prabhu, and Shehzad~\cite{N}, and exact finite-instrument calibration.

\subsection{Operational experiment, exterior clock, and visibility criterion}\label{subsec:protocol}

Throughout we use units $G=c=1$, signature $(-+++)$, zero cosmological constant, and fixed ADM mass $M>0$. Fix a static spherically symmetric comparison geometry and a marking rule before choosing the waves. Mark a timelike exterior observing tube with spherical cuts $S_t$ at reference areal radius $R=6M$ and inner cuts $S_t^{\rm in}$ at a fixed radius $r_i$ in the flat core. Labels $R$ and $t$ merely specify where observables are read; all geometric quantities are computed on the exact physical vacuum metric $\widehat{g}$.

On any closed spacelike two-sphere $S$ with area $|S|$ and future outgoing and ingoing null normals $\ell_+,\ell_-$ normalized by $\widehat{g}(\ell_+,\ell_-)=-2$, define areal radius and Hawking mass
\begin{equation}\label{eq:hawking}
\begin{gathered}
r_A(S)=\sqrt{\frac{|S|}{4\pi}},\\
m_H(S)=\frac{r_A(S)}{2}\!\left(1+\frac{1}{16\pi}\int_S \theta_+\theta_-\,dA\right),
\end{gathered}
\end{equation}
where $\theta_\pm$ are the null expansions. Let $b_{\rm tube}$ be the induced Lorentzian metric on the observing tube, and let $z_\xi(t)$ follow the future unit normal to its cuts within the tube from angular label $\xi$ on $S_0$. The normal-clock rate and least elapsed proper time between cuts $s\le t$ are
\begin{equation}\label{eq:clock}
\begin{gathered}
c(t,z)=\bigl[-b_{\rm tube}^{-1}(dt,dt)\bigr]^{-1/2},\\
\Delta\tau_{\rm obs}(s,t)=\min_\xi\int_s^t c\bigl(u,z_\xi(u)\bigr)\,du .
\end{gathered}
\end{equation}
The minimum over $\xi$ is taken \emph{after} integrating proper time along each observer worldline, and $c(t,z)$ is compared with the static Schwarzschild rate $c_0=\sqrt{1-2M/R}=\sqrt{2/3}$ at $R=6M$.

A prefix $0\le t\le T$ \emph{passes} if on every outer cut $S_t$ ($0\le t\le T$), the induced metric lies within a fixed open uniform-norm roundness tolerance of the reference round sphere after area normalization, the cut is untrapped ($\theta_+>0$, $\theta_-<0$), $|r_A(S_t)/R-1|\le 0.01$, $m_H(S_t)\ge M/2$, and \emph{every event} inside or on the tube ($r\le R$) during $0\le t\le T$ admits a future null geodesic of infinite physical affine length reaching a regular portion of anchored future null infinity $\mathscr{I}^+$. Here $\mathscr{I}^+$ continues the early Schwarzschild exterior, and arrival may occur after $S_T$. For initial data $d$, let $\mathcal{L}(d)$ be the supremum of $\Delta\tau_{\rm obs}(0,T)$ over passing prefixes $[0,T]$ ($\mathcal{L}(d)=0$ if the launch slice $t=0$ fails).

\subsection{Confinement guarantees and perturbation thresholds}\label{subsec:thm12}

The first two theorems state the two confinement orders of choice for the static shell target (proved in the Technical Supplement, Confinement Sections~1--10 and Appendices~T, J, and O).

\begin{theorem}[Prescribed duration and weak approximation]\label{thm:prescribed}
Fix $M>0$, a sufficiently small positive limiting shell thickness $\epsilon>0$, and the marking of Section~\ref{subsec:protocol}. There exists a family of smooth, complete, one-ended vacuum initial data on $\mathbb{R}^3$, flat near the center and exactly constant-time Schwarzschild outside a fixed annulus $\mathcal{D}=(a_-,d_+)\subset(0,3M)$, such that for every finite $T>0$ and $0<\eta\le 0.01$ a member passes on $[0,T]$ and obeys
\begin{equation}\label{eq:thm1_err}
\begin{gathered}
\sup_{0\le t\le T}\!\biggl(
\left|\frac{r_A(S_t)}{R}-1\right|+
\left|\frac{m_H(S_t)}{M}-1\right|\\
{}+\frac{|m_H(S_t^{\rm in})|}{M}+
\sup_{S_t}|c-c_0|\biggr)<\eta .
\end{gathered}
\end{equation}
As $h=1/N\to 0$ on $[0,T]$, the diameter crossing time approaches $2c_0 L_R=2c_0\int_0^R(D/A_\infty)\,dr$. A positive-weight launch patch completes at least linearly many orbits in $T$ up to bounded endpoint error, the slice wave stress converges weakly uniformly on $[0,T]$ with normal energy converging to $M$, and short affine averages of squared shear on central outgoing pencils converge inside the shell to $8\pi(\alpha_c/A_\infty)^2(\rho+p_r)$ while vanishing in empty margins. Choosing $T_j=2Rj$ and $\eta_j=1/(100j)$ gives data $d_j$ with
\begin{equation}\label{eq:thm1_seq}
\begin{gathered}
\inf_{0\le t\le T_j}\frac{m_H(S_t)}{M}\ge 1-\frac{1}{100j},\\
\frac{\mathcal{L}(d_j)}{2R}\ge\frac{\Delta\tau_{{\rm obs},j}(0,T_j)}{2R}\ge c_0 j-0.01 .
\end{gathered}
\end{equation}
Moreover, moving the exterior bend outward along a diagonal exhaustion yields smooth asymptotically flat vacuum spacetimes converging locally uniformly in metric and weakly in $L^p_{\rm loc}$ ($1\le p<\infty$) of first derivatives to the entire future static massless Einstein--Vlasov shell spacetime, answering~\cite[Section~8.9.3]{HL}.
\end{theorem}

Reversing the order of quantifiers, fix the support, derivative orders, operators, and measurements first, and draw the Gaussian coordinates once at dyadic $N=1/h$. In mass units (lengths in units of $M$, extrinsic curvature in units of $M^{-1}$), measure marked physical differences $(\Delta\Gamma,\Delta K)$ supported in a fixed compact region $\mathcal{K}=\{r_c\le r\le d_+\}$ containing the shell and a flat collar (unchanged exterior and $S_0^{\rm in}$, no symmetry imposed) by
\begin{equation}\label{eq:Dpk}
D_{p,k}=\|\Delta\Gamma\|_2+\sum_{j=0}^{k}p^j\bigl(\|\partial^{j+1}\Delta\Gamma\|_2+\|\partial^j\Delta K\|_2\bigr),
\end{equation}
evaluated in fixed charts with smooth background norms. For a frozen host $d_h$ and $\tau>0$, let $\mathcal{R}_{p,k}(d_h,\tau)$ be the infimum of $D_{p,k}$ over all smooth exact vacuum data agreeing with $d_h$ outside $\mathcal{K}$ that fail before proper time $\tau$ (empty infimum $+\infty$).

\begin{theorem}[Frozen preparation, guaranteed lifetime, and perturbation thresholds]\label{thm:frozen}
Under the static vacuum preparation of Section~\ref{sec:shell_conformal}, there exist joint events $\mathcal{G}_N$ with $\Pr(\mathcal{G}_N)\to 1$ as dyadic $N=1/h\to\infty$, constants $c_*,C_*,\alpha>0$, and a fixed integer $k=m_{\rm e}+2\ge 10$ such that for all sufficiently large dyadic $N$ and every realization in $\mathcal{G}_N$, the frozen pair $d_h$ passes at least to
\begin{equation}\label{eq:tau_h}
\tau_h=M\bigl(c_0-h^\alpha\bigr)\sqrt{\log^{\circ 7}(1/h)},
\end{equation}
where $\log^{\circ 7}$ is seven successive natural logarithms. Moreover,
\begin{equation}\label{eq:Rpk}
c_* h^{1.53}\!\left(\frac{p}{h}\right)^{k-0.47}
\le \mathcal{R}_{p,k}(d_h,\tau)
\le C_*\sqrt{p}
\end{equation}
for all $0<p\le h$ and $0<\tau\le\tau_h$, with constants independent of $p,h,\tau$; the upper bound holds for every $\tau>0$. At every qualifying host $d_h$, allowing arbitrarily fine structure gives zero failure infimum in $D_{0,0}$ and in $\|\Delta\Gamma\|_{C^0}+\|\Delta\Gamma\|_{H^s}+\|\Delta K\|_{H^{s-1}}$ for every $1\le s<3/2$, realized by an off-center local implosion in the flat collar at fixed ADM mass (Proposition~\ref{prop:collapse}), contrasting with a surviving $O(h)$ quadrupole shell mode (Lemma~\ref{lem:diff}) and an $O(1)$ outgoing half-mass leakage with continued visibility (Proposition~\ref{prop:leakage}).
\end{theorem}

The event $\mathcal{G}_N$ is specified \emph{before} drawing and controls all neighbors inside the lower bound of~\eqref{eq:Rpk} simultaneously, including perturbations chosen after inspecting the realized waves; $\tau_h$ is a lower guarantee, not an exit time.

\subsection{Resolved lifetime and two opposite fates}\label{subsec:thm3}

Now vary only the occupied wave directions inside the shell at identical initial stress using the reduced kinetic occupation $k_{\rm dyn}(r,z)$ of Section~\ref{subsec:kinetic_shell}, where $z=p_r/(DJ)$ and $Z=\sqrt{z^2+r^{-2}}$ (full proofs appear in Appendices~L, A--P, B--C, D, and E--H of the Technical Supplement).

\begin{theorem}[Resolved lifetime and two fates]\label{thm:resolved}
Fix $M>0$, a sufficiently thin positive width $\epsilon>0$ in~\eqref{eq:k_eq}, the marking at $R=6M$, and any finite angular order $l\ge 2$. There exist two smooth controls $g_E,g_O$, even and odd in $z$ and compactly supported strictly inside the positive interior of the equilibrium layer, such that
\begin{equation}\label{eq:controls}
\begin{gathered}
k_{\mathbf{a}}=k+a_E g_E+a_O g_O,\\
\int_{\mathbb{R}} Z\!\left(\frac{z}{Z}\right)^j g_i(r,z)\,dz=0
\qquad(i=E,O;\ 0\le j\le l)
\end{gathered}
\end{equation}
at every radius $r$, preserving the full occupied disk and the entire initial kinetic metric, second form, lapse, and stress. Set
\begin{equation}\label{eq:Bpm}
B_+=a_E+a_O,\qquad B_-=a_E-a_O .
\end{equation}
Fix $C_0\ge 1$. In each orientation to be tested, take $\beta=|B_\pm|>0$ sufficiently small with $|a_E|+|a_O|\le C_0\beta$. For every sufficiently small dyadic $h=1/N$ depending on this preparation (and any chosen finite list of distinct controls), there exist smooth, complete, exact vacuum Cauchy data on $\mathbb{R}^3$---carrying both polarizations, flat in the core, and exactly Schwarzschild of mass $M$ outside $\mathcal{D}$---satisfying:
\begin{enumerate}
\item[(i)] \emph{Signed launch reading and early radiation bound.} The single-datum reading $\widehat{B}_\pm$ of Section~\ref{subsec:instrument} obeys $|\widehat{B}_\pm-B_\pm|<\beta^2$. During the long near-static stage, the tube retains nearly all of $M$ while a positive-weight patch makes many circuits, and the collective radial mass signal grows to a fixed small amplitude while cumulative early news energy at anchored null infinity stays strictly below $M|\widehat{B}_\pm|^2$.
\item[(ii)] \emph{Positive sign ($B_\pm>0$).} The tube mass falls below $M/2$, every null geodesic in that orientation escapes to ordinary null infinity, the development is causally geodesically complete in that direction with a regular timelike infinity $i^\pm$, and the total integrated Bondi news energy in the initial rest frame is exactly $M$.
\item[(iii)] \emph{Negative sign ($B_\pm<0$).} A closed strictly trapped sphere forms inside the tube in that orientation, an open region loses causal contact with the anchored end, and in forward time there is an event horizon relative to that end and future null incompleteness.
\end{enumerate}
For either sign, first failure of the marked experiment at $R=6M$ obeys
\begin{equation}\label{eq:thm3_lifetime}
\boxed{\displaystyle
\frac{\mathcal{L}_h}{M}=C_\epsilon\log\frac{1}{|\widehat{B}_\pm|}+O(1),
\qquad
C_\epsilon=\frac{\sqrt{2/3}}{\alpha_c M\lambda},}
\end{equation}
where $\lambda>0$ is the unique simple radial growth rate of the static kinetic equilibrium in central time and $\alpha_c$ is the central lapse in exterior units. The $O(1)$ remainder is uniform as $\beta\downarrow 0$ at fixed $\epsilon$, controls, $C_0$, and protocol. On the positive side the first half-mass crossing separately obeys~\eqref{eq:thm3_lifetime}; on the negative side earlier escaping launches and later blocked launches bracket first loss of visibility. Taking $\epsilon\downarrow 0$ after the fixed-width limit gives $C_\epsilon=(9\sqrt{3}/4)\bigl(1-\tfrac{5}{24}\delta+o(\delta)\bigr)$ with $\delta=1-3\alpha_c$.

Furthermore, for any prescribed finite list of distinct small controls $\mathbf{a}=(a_E,a_O)$ (including $\mathbf{a}=0$ for comparison windows), one sufficiently small dyadic $h$ and one common Gaussian vector realize every entry via separate exact constraint solves at common mass, annulus, momentum band, and carrier; for every fixed derivative order $j\ge 0$,
\begin{equation}\label{eq:coupled_dist}
D_{h,j}(d_{\mathbf{a}},d_{\mathbf{a'}})\asymp|\mathbf{a}-\mathbf{a'}|.
\end{equation}
\end{theorem}

Table~\ref{tab:two_fates} displays a concrete pair constructed together at common scales and carrier: both have complete pasts with incoming energy $M$ (excluding any hidden past trap on the collapsing member), yet evolve to opposite futures while separated by $D_{h,j}\asymp\beta$. Reversing orientation on $(0,-\beta)$ uses the identical physical Cauchy datum with the sign of $K$ reversed; timing either history never changes its waves or resolves its constraints again. At fixed separation,~\eqref{eq:coupled_dist} remains positive as $h\to 0$ while the guaranteed ball~\eqref{eq:Rpk} shrinks, whereas the required resolution $h$ depends on the list and on $\beta$.

\begin{table}[t]
\caption{Two smooth vacuum data from Theorem~\ref{thm:resolved} sharing mass $M$, annulus $\mathcal{D}$, momentum band, carrier $h$, and initial angular moments through order $l\ge 2$, separated by $D_{h,j}\asymp\beta$ and realizing opposite futures from complete pasts.}
\label{tab:two_fates}
\begin{ruledtabular}
\setlength{\tabcolsep}{2pt}\small\begin{tabular}{lll}
$(a_E,a_O)$ & Past ($B_-$) & Future ($B_+$) \\
\hline
$(\beta,0)$ & Complete, $E_{\rm in}=M$ & Complete, $E_{\rm out}=M$ \\
$(0,-\beta)$ & Complete, $E_{\rm in}=M$ & Trap and horizon \\
\end{tabular}
\end{ruledtabular}
\end{table}

\section{Detached Kinetic Shell, Optical-Phase Obstructions, and Conformal Realization}\label{sec:shell_conformal}

To keep main-text notation uniform, we denote the static radial metric factor by $D=(1-2m/r)^{-1/2}$, the shell interval by $[r_{\rm in},d]\subset\mathcal{D}=(a_-,d_+)\subset(0,3M)$, the central-normalized lapse by $A_c$ ($A_c(0)=1$), the central lapse in exterior units by $\alpha_c=1/A_c(\infty)$, and the exterior-normalized lapse by $A_\infty=\alpha_c A_c$ ($A_\infty(\infty)=1$).

\subsection{Detached inner-branch shell and reduced level law}\label{subsec:kinetic_shell}

Write the static spherically symmetric comparison metric as
\begin{equation}\label{eq:static_bg}
\begin{gathered}
b=-A^2\,dt^2+\gamma,\qquad \gamma=D(r)^2\,dr^2+r^2\,d\omega^2,\\
D=(1-2m/r)^{-1/2},
\end{gathered}
\end{equation}
with $A=A_c$ in central time, $A=A_\infty$ in exterior time, and optical radius $B(r)=r/A(r)$. Let $J>0$ be angular momentum magnitude, $z=p_r/(DJ)$, and $Z=\sqrt{z^2+r^{-2}}$. On a static metric, $q=A_c^2 Z^2=E_c^2/J^2$ is conserved. Because null characteristics at fixed $p_r/J$ are independent of $J$, the geometry depends on the full distribution $f_{\rm full}$ solely through
\begin{equation}\label{eq:k_dyn}
k_{\rm dyn}=16\pi^2\int J^3 f_{\rm full}\,dJ,
\end{equation}
with $m_r=\frac{1}{2}\int Z k_{\rm dyn}\,dz$ and $4\pi r^2 p_r=\frac{1}{2}\int(z^2/Z)k_{\rm dyn}\,dz$.

Following~\cite[Sections~2--4]{AFT} and~\cite[Eqs.~(82)--(94)]{G}, set initial inner radius $r_{\rm in}=1$ and $A_c(0)=1$, and prescribe on the detached inner bound component alone:
\begin{equation}\label{eq:k_eq}
k(q)=2\epsilon^{-3/2}\Xi\!\left(\frac{q^{-1}-1}{2\epsilon}\right),\quad
\Xi(s)=\begin{cases}e^{-1/s},&s>0,\\0,&s\le 0.\end{cases}
\end{equation}
Lift to a smooth phase-space density via $f_{\rm full}=(k_{\rm dyn}/2)b_J(J)$ using a smooth squared bump $b_J$ in $1<J<2$ normalized by $8\pi^2\int J^3 b_J\,dJ=1$. (Confinement Section~2 also treats smooth energy cutoffs and gives the exact bridge to~\eqref{eq:k_eq}, fixing the lift and initial operators before drawing common Gaussian coordinates.)

Setting $X=(r-1)/\epsilon$, $\mathcal{Z}=(r^2/A_c^2-1)/(2\epsilon)$, and $v_s=\sqrt{1-2m}$, the $\epsilon=0$ limit reduces by differentiating $v_s\mathcal{Z}_X$ without dividing by the edge density to
\begin{equation}\label{eq:thin_arc}
\begin{gathered}
P_*(\mathcal{Z})=\frac{2^{5/2}}{3}\int_0^{\mathcal{Z}}(\mathcal{Z}-s)^{3/2}\,d\Xi(s),\\
v_s\mathcal{Z}_X=3v_s-2,\qquad P_*=\tfrac{1}{2}(1-v_s)(3v_s-1).
\end{gathered}
\end{equation}
Starting from the flat core ($v_s=1$, $\mathcal{Z}_X=1$), the arc turns smoothly at $v_s=2/3$, $P_*=1/6$ ($\mathcal{Z}_{XX}<0$) and returns transversely to $\mathcal{Z}=0$ at finite $X_{\rm exit}$ with $v_s=1/3$, $m=4/9$, and $\mathcal{Z}_X=-3$, keeping $1-2m\ge 1/9$. Smooth dependence yields for all small $\epsilon>0$ a compactly supported shell $[r_{\rm in},d]$ with $d=1+\epsilon(X_{\rm exit}+O(\epsilon))$, $M=4/9+O(\epsilon)$, and vacuum on both sides, recovering the thin-shell limits $d/M\to 9/4$ and $\alpha_c=\sqrt{1-2M/d}/d\to 1/3$ of~\cite[Eq.~(93)]{G}.

Rescaling to target mass $M$ and switching to $A_\infty=\alpha_c A_c$ puts $2M<r_{\rm in}<d<3M$. Since $B_{\rm ext}(r)=r/\sqrt{1-2M/r}$ has its unique exterior minimum $3\sqrt{3}M$ at $r=3M$, while the boundary impact parameter $b_0=B(r_{\rm in})=B(d)$ satisfies
\begin{equation}\label{eq:b0}
\frac{b_0}{M}\longrightarrow\frac{27}{4}>3\sqrt{3}=\frac{B_{\rm ext}(3M)}{M},
\end{equation}
a strict forbidden band separates the occupied inner branch from the empty escaping exterior branch. Every occupied ray has $\beta_{\rm imp}=J/E_\infty\ge b_0$, stays in $[r_{\rm in},d]$, and orbits with angular speed $d\varphi/dt=\beta_{\rm imp}/B^2\ge\omega_*:=b_0/\max_{[r_{\rm in},d]}B^2>0$.

\subsection{Optical-phase and strong multi-stream obstructions}\label{subsec:obstruction}

Circulating null orbits immediately explain why regular eikonal phases and strong null-dust approximations fail in finite time (Confinement Section~2).

\begin{proposition}[Optical-phase and multi-stream obstructions]\label{prop:obstruction}
On the static shell~\eqref{eq:static_bg}--\eqref{eq:k_eq}:
\begin{enumerate}
\item[(i)] No smooth real eikonal gradient persists along any occupied ray beyond time $\pi/\omega_*$: rotating the orbital plane gives a transverse Jacobi field $j$ of signed length $r\sin(\varphi-\varphi_0)$ vanishing half a turn apart, contradicting $0=\int(|j'|^2-\langle j,\mathcal{R}j\rangle)\,ds=\int|j'-Sj|^2\,ds$ for the screen shape operator $S$.
\item[(ii)] For any finite or countable family of smooth null-dust streams $L_i=(du_i)^\sharp$ with $\Div(q_i L_i)=0$, $q_i\ge 0$, and $\mathcal{S}=\Ric=\sum_i q_i\,du_i^{\otimes 2}$, every compactly supported smooth test $\psi$ obeys
\begin{equation}\label{eq:stream_bound}
\int \psi^2\mathcal{S}^{ab}\mathcal{S}_{ab}\,dV\le 2\int\mathcal{S}^{ab}\partial_a\psi\,\partial_b\psi\,dV .
\end{equation}
Hence any sequence of smooth multi-stream geometries converging locally uniformly in metric and strongly in $L^2_{\rm loc}$ of stress to this shell on $(0,T)$ with vacuum margins obeys $T^2\le(\pi/4)\bigl[\int(\rho/A_\infty)\,dV_\gamma\bigr]/\bigl[\int A_\infty(\rho^2+p_r^2+2p_T^2)\,dV_\gamma\bigr]=O\bigl(r_{\rm in}(d-r_{\rm in})\bigr)$.
\end{enumerate}
\end{proposition}

Proposition~\ref{prop:obstruction} isolates why finite-phase~\cite[Theorem~1.3]{T} and purely local~\cite[Theorem~1]{W} realizations leave long-time confinement open: one must propagate a phase-space law through foci and realize its stress from quadratic products of weakly converging derivatives.

\subsection{Conformal closure and proof of Theorem~\ref{thm:prescribed}}\label{subsec:thm1_proof}

\begin{figure*}[t]
\centering
\IfFileExists{Result.pdf}{\includegraphics[width=\linewidth]{Result.pdf}}{}
\caption{Radial spacetime geometry of the asymptotically flat vacuum geon and contrasting off-center local implosion. Left: baseline preparation on $\mathbb{R}^3$. The flat core ($r<a_-$) holds inner cut $S_t^{\rm in}$ at $r_i$ and flat collar $r_c\le r<a_-$; the circulating high-frequency wave shell occupies $[r_{\rm in},d]\subset\mathcal{D}=(a_-,d_+)\subset(0,3M)$, bounded outside by exact Schwarzschild data ($r>d_+$) of mass $M$. Normal clocks on $S_t$ at $R=6M$ tick at $c\approx c_0=\sqrt{2/3}$ while measuring $m_H(S_t)\approx M$ and $m_H(S_t^{\rm in})\approx 0$. Beyond $r_b>R$, a hyperboloidal bend reaches conformal $\mathscr{I}^+$ ($q_{\rm inv}=1/r=0$), buffered from the stationary cap ($q_{\rm inv}<0$) by a slow-cone barrier; every interior event ($r\le R$) emits a ray crossing $\mathscr{I}^+$ transversely with infinite physical affine length. Right: off-center insertion of a rescaled implosion pulse in $B(z,b_*)\subset\{r_c<r<a_-\}$ compensated inside $\mathcal{D}'$ at unchanged ADM mass $M$ and unchanged exterior ($r>d_+$). Despite no initial closed embedded weakly outer trapped surface and an unchanged early static cylinder at $R=6M$, a future trapped sphere $S_*$ bounding compact ball $B_*$ forms on scale $O(\ell M)$ and intercepts every signal from $z$, forcing $\mathcal{L}(d_h^{\rm ins})=0$.}
\label{fig:geon_geometry}
\end{figure*}

Fix the nested radial hierarchy
\begin{equation}\label{eq:hierarchy}
0<r_i<r_c<a_-<r_{\rm in}<d<d_+<3M<R=6M<r_b,
\end{equation}
shown in Fig.~\ref{fig:geon_geometry} (Confinement Sections~3--6). Beyond $r_b$, bend the slices via $\tau=t-H(r)$~\cite[Zc3.3, p.~95]{I}, smoothing $\max\{0,r_*+cq_{\rm inv}-C\}$ ($q_{\rm inv}=1/r$, $c>0$) so $0\le H'<(1-2M/r)^{-1}$; the wedge $0\le t\le H(r)$ outside $r_b$ depends solely on the unchanged Schwarzschild exterior. Transitioning $\Omega$ smoothly from $1$ to $q_{\rm inv}$ puts $g=\Omega^2 b$ into the regular conformal form
\begin{equation}\label{eq:conformal_sch}
g=-P_s\,du_s^2+2\,du_s\,dq_{\rm inv}+d\omega^2,\;
P_s=q_{\rm inv}^2(1-2Mq_{\rm inv}),
\end{equation}
with $u_s=\tau+cq_{\rm inv}-C$. Across $\mathscr{I}^+$ ($q_{\rm inv}=0$) into $q_{\rm inv}<0$, the slices stay spacelike ($|d\tau|_g^2=-2c+c^2 P_s<0$), the $2Mq_{\rm inv}^3 du_s^2$ term makes the Weyl tensor smoothly divisible by $q_{\rm inv}$, and the parallel null tractor $(q_{\rm inv},\nabla^g q_{\rm inv},-q_{\rm inv}(1-2Mq_{\rm inv})/2)$ of~\cite[Eq.~(32.1)]{III} extends continuously. Beyond a negative vacuum band where $n(q_{\rm inv})\le-\kappa<0$, closing the slice into $S^3$ with a stationary round cap carrying $X=\Omega^{-2}\Ein(\Omega^{-2}g)$ and taking auxiliary acoustic speed $\eta_0$ small enough traps all forward slow cones from $X$ inside $\{\Omega<-c_{\rm cap}\}$, verifying~\cite[Assumption~32.2]{III}. For observations through $T$, evolve over $0\le\tau\le T+B_0$ with travel budget $B_0=4(L_R+L_\infty+R)$, $L_\infty=L_R-r_*(R)+C$.

Splitting $8\pi f_{\rm full}\,d\mu_x$ equally between $\pm\zeta$ with screen matrix $\mathrm{Id}_2/2$ yields a reversal-conjugate measure $d\mathcal{F}_x$ of trace moment $8\pi\mathsf{T}$~\cite[Eqs.~(32.9)--(32.10)]{III}. Because an open patch of $S^2$ spans all four normal constraint slots $(2,\omega)$ even at zero initial current, the supported right inverse~\cite[Proposition~35.1, Lemmas~35.2--35.3]{III} yields smooth exact vacuum data $(\Gamma_h,K_h)$ at dyadic $N=1/h$, unchanged outside $\mathcal{D}$ (ADM mass $M$). Lifting via~\cite[Proposition~35.4]{III} and evolving via~\cite[Theorems~32.1 and 32.4]{III} produces, on events of probability tending to one,
\begin{equation}\label{eq:C0C1}
\|g_h-g\|_{C^0}+\|\Omega_h-\Omega\|_{C^1}\le C_T h\sqrt{1+\log N}.
\end{equation}
On $y=\Omega_h>0$ below the upper face, $X=0$ and $\widehat{g}_h=y^{-2}g_h$ is Ricci-flat; near $y=0$, $dy/d(-\tau)\ge -C_h y$ prevents backward exit. Gluing the early Schwarzschild wedge along its rising spacelike boundary via~\cite[Zc2.6, p.~92]{I} yields a globally hyperbolic development on complete $\mathbb{R}^3$, embedded into the maximal development by~\cite[Theorem~2.8, p.~12]{S}.

Four mechanisms complete Theorem~\ref{thm:prescribed}:
(1) Outward radial comparison rays from every $(t_0,r_0)\in[0,T]\times[0,R]$ cross $y=0$ transversely with $dy/ds<-1/2$ by~\cite[Theorem~37.1]{III}, giving infinite physical affine length $\int^{s_h}y^{-2}\,ds=\infty$, while~\cite[Ga3.1--Ga3.4, pp.~674--675]{I} and Raychaudhuri focusing rule out signaling from any closed future trapped surface to this anchored end.
(2) Inserting transported cutoffs missing tube collars via~\cite[Lemma~34.12]{III} suppresses leading derivatives near $r=r_i,R$, yielding
\begin{equation}\label{eq:collar_C1}
\|\widehat{g}_h-b\|_{C^1(\text{tube collars})}\le C_T h^{\alpha_T},\qquad \alpha_T>0,
\end{equation}
which gives~\eqref{eq:thm1_err}, $c\to c_0$, diameter times $2c_0 L_R+o_T(1)$, and at least $\lfloor\omega_* T/(2\pi)\rfloor-1$ circuits on a positive-weight patch.
(3) Purely spatial short-line averages of length $h^{1-\delta}$~\cite[Proposition~36.2]{III} give uniform-in-time slice convergence of $Q^h_{\alpha\beta}=\frac{1}{4}\gamma^{ik}\gamma^{jl}(\nabla^b_\alpha w)_{ij}(\nabla^b_\beta w)_{kl}$ ($w=\widehat{g}_h-b$) to $8\pi\mathsf{T}_{\alpha\beta}$ (total energy $E_h\to M$, patch energy $E_{\chi,h}\to c_\chi M>0$), while central outgoing pencils obey the short-average shear law~\cite[Eq.~(37.5)]{III}.
(4) Taking $T_j=2Rj$, $\eta_j=1/(100j)$ with clock control extending past $t_0+2L_R+R\eta_j$ proves~\eqref{eq:thm1_seq}, and moving the bend outward while matching even moments through order $2j$ on growing boxes yields uniform integrability and weak $L^p_{\rm loc}$ ($1\le p<\infty$) convergence~\cite[Section~8.9.3]{HL}.

\section{Frozen Realizations, Perturbation Costs, and Control Experiments}\label{sec:frozen}

Fixing one Gaussian draw at dyadic $N=1/h$ before inspecting perturbations requires difference estimates at fixed draw and time control (Confinement Sections~7--10 and Appendices~T, J, and O).

\subsection{Supported difference lemma and quadrupole shell mode}\label{subsec:diff_lemma}

In mass units with order-one elliptic weight $\Lambda_0$, weighted data $z=(\Lambda_0\delta\Gamma,\delta K)$, and carrier-weighted norm
\begin{equation}\label{eq:weighted_norm}
\|z\|_{\sigma,b}^2=\sum_{j\ \text{dyadic}\ge 1}j^{2\sigma}(1+j/N)^{2b}\|P_j z\|_2^2,\qquad s'=0.53,
\end{equation}
fix evolution order $m_{\rm e}\ge 8$, $k=m_{\rm e}+2$, and a higher preparation order $m_{\rm p}$. In~\cite[Eqs.~(35.6)--(35.8), pp.~267--270]{III}, constrained data read $z(x,\lambda)=r+\mathcal{C}(A_*+A_e+A_r+\lambda A_\psi+\sum_i Z_i)$ with $x=(r,e)$, solving $\mathcal{F}_N(x,\lambda)=b_N+\mathcal{A}x+\lambda U(\psi)+E_N(x,\lambda)=0$, where $A_r$ pairs the low part of $r$ below $K_*\asymp N^{1-0.0001}$ with the leading Gaussian $A_*$, and $Z_i$ are centered quadratic corrections independent of $(x,\lambda)$. Subtracting the baseline equation at a frozen draw gives (Confinement Section~7):

\begin{lemma}[Supported difference lemma and quadrupole mode]\label{lem:diff}
Freeze the Gaussian draw and baseline solution $x_0$ on an event where $DE_N$ on scaled balls has norm $\delta_N=O(N^{-\epsilon_1})$ ($\epsilon_1>0$).
\begin{enumerate}
\item[(i)] Given an angular modulation $\psi$ with $U(\psi)=0$ and a smooth weighted tail $b_\ell$ of norm $O(\ell)$ on $\mathcal{D}$ or a connected punctured domain with bounded supported right inverse $B_*$, leaving exterior-of-domain residual $F_\ell$ of norm $O(\ell)$, for $0\le\ell,|\lambda|\le A_*' h$ the subtracted equation
\begin{equation}\label{eq:diff_eq}
\begin{aligned}
y=-B_*\bigl[&\mathcal{A}(b_\ell,0)-F_\ell\\
&+E_N(x_0+(b_\ell,0)+y,\lambda)-E_N(x_0,0)\bigr]
\end{aligned}
\end{equation}
has a unique smooth contraction solution with $\|y\|\le C(\ell+\delta_N|\lambda|)$, leaving residual $F_\ell$ off the domain. In physical differences, $A_*$ and $\sum_i Z_i$ cancel, and the shell correction alters first jets by at most $O((\ell+\|y\|)N^{3/2-s'})$ plus $O((\ell+\|y\|)(1+\log N)^C)$. For any finite vector $t$ of paired angular columns and smooth free slots $b(t)$ obeying $\mathcal{A}(b(t),0)+\sum_j t_j U(\psi_j)=0$, the same contraction gives $\|y\|\le C\delta_N|t|$ and $\|\partial_t y\|\le C\delta_N$.
\item[(ii)] Taking $b_\ell=F_\ell=0$ on $\mathcal{D}$ and the centered $\ell=2$ modulation
\begin{equation}\label{eq:quad_psi}
\psi=b_2(r)Y(\hat{x})\bigl(u^2-a_2(x)\bigr),\qquad
a_2(x)=\frac{\int u^2\,dW_x}{\int dW_x},
\end{equation}
gives $U(\psi)=0$ and exact vacuum data $\Gamma_\lambda$ with $D_{h,k}\asymp|\lambda|$. Polarizing $\mathcal{P}(\Gamma)=\frac{1}{4}\int b_2 Y|\nabla^\gamma_{e_r}(\Gamma-\gamma)|_\gamma^2\,dV_\gamma$ on the same draw resolves arbitrarily small nonzero $|\lambda|\le A_*' h$:
\begin{equation}\label{eq:quad_readout}
\begin{gathered}
\frac{\mathcal{P}(\Gamma_\lambda)-\mathcal{P}(\Gamma_0)}{\lambda}\\
=2\int b_2^2 Y^2\!\int(u^2-a_2)^2\,dW_x\,dV_\gamma+O(N^{-\epsilon_2}),\quad \epsilon_2>0.
\end{gathered}
\end{equation}
\end{enumerate}
\end{lemma}

\subsection{Iterated-logarithm persistence and lower threshold of Theorem~\ref{thm:frozen}}\label{subsec:thm2_lower}

Let $Z=(\Lambda_0\Delta\Gamma,\Delta K)$ be the weighted physical difference of any admissible exact vacuum neighbor in $\mathcal{K}$ from $d_h$ satisfying
\begin{equation}\label{eq:Z_cond}
\|Z\|_{s',m_{\rm e}+1}\le C_0 h
\end{equation}
for $C_0>0$ fixed prior to drawing. Certifying uniform persistence of $d_h$, all neighbors obeying~\eqref{eq:Z_cond}, and the quadrupole family~\eqref{eq:quad_psi} through $T_N=M\sqrt{\log^{\circ 7}N}$ rests on four mechanisms (Confinement Section~8 and Appendix~T):
(1) \emph{Parameter-dependent lift without a covering net.} Absorbing the quadratic Taylor pairing $2T_2(Z_<,\widetilde{A})$ (low increment below $K_*$ against localized carrier) into the parameter-dependent linear field while leaving $Z/(C_0 h)$ unevaluated uses the summable band weight $j^{3/2-s'-1}=j^{-0.03}$, gaining $N^{-1}$ in both orientations; because Gaussian independence in~\cite[Lemmas~33.2--33.3, Propositions~34.9, 36.2]{III} acts before evaluating parameters, envelopes hold simultaneously for perturbations chosen after seeing the draw (Appendix~T.1).
(2) \emph{Six-level iterated-logarithm hierarchy.} With $S=\sqrt{\log^{\circ 7}N}+B_0$ and $G_j=\exp^{\circ j}(C(1+S))$, $\log G_6=o(\log\log N)$ keeps every $G_j$ through level six at $N^{o(1)}$. Flow/frame jets cost $G_1$; band ratios, spectral gap inverses, and capped acoustic speed cost $G_2$; prescribed-path propagators cost $G_3$. Closing the low-norm bootstrap $R_b$ for $N\|r\|_{s,m_{\rm e}}$ and $N\|Dr\|_{-d,m_{\rm e}-2}$ ($s=0.505$, $d=0.465$) at $G_4$ \emph{before} summing free-index paths closes ordered-simplex integration at $G_5$ (Appendices~T.2--T.4).
(3) \emph{Zero-data difference multiplier.} All seven forcing channels in~\cite[Section~34.6.5]{III} retain strictly negative powers of $N$ (tightest $N^{-0.0000495}$). For the highest-frequency paraproduct $J$~\cite[Lemma~34.11]{III}, direct band conversion controls $N\|Jr\|_{-d,m_{\rm e}-2}=O(N^{-\epsilon})$, while isolating the zero-data difference $(D-J)(r-r_{\rm lin})=Jr_{\rm lin}$ lets the exponential multiplier $G_6\exp(G_6\sqrt{1+\log N})=N^{o(1)}$ act solely on $Jr_{\rm lin}$, which carries a strict inverse power from spare regularity.
(4) \emph{Low-field commutator cancellation.} Differentiating $[K(b),F(b)]=0$ gives $[K(0),F'(0)[b_L]]+[K'(0)[b_L],F(0)]=0$; adding the quantization of $F'(0)[b_L]$ cancels the $O(1)$ insertion from $N$ times low coefficients $b_L$ (Appendix~T.5), preserving collar $C^1$ control and giving on $\mathcal{G}_N$
\begin{equation}\label{eq:growing_err}
\begin{gathered}
\sup_{0\le t\le T_N}\!\biggl(\left|\frac{r_A}{R}-1\right|+\left|\frac{m_H}{M}-1\right|\\
{}+\frac{|m_H^{\rm in}|}{M}+\sup_{S_t}|c-c_0|\biggr)\le N^{-\alpha}
\end{gathered}
\end{equation}
and transverse escape of all interior events, hence $\Delta\tau_{\rm obs}(0,T_N)\ge\tau_h$. The dyadic comparison $j^{s'}(1+hj)^{m_{\rm e}+1}\le p^{-s'}(h/p)^{m_{\rm e}+1}(1+pj)^k$ ($k=m_{\rm e}+2$, $0<p\le h$) yields $\|Z\|_{s',m_{\rm e}+1}\le C p^{-s'}(h/p)^{m_{\rm e}+1}D_{p,k}$, establishing the lower bound in~\eqref{eq:Rpk}.

\subsection{Off-center local implosion versus outgoing redistribution}\label{subsec:controls}

Vacuum black-hole formation from flat-center Cauchy data with positive initial barriers was proved by Li and Yu~\cite[Main Theorem, Section~5.3]{LY}, and multi-region collapse was analyzed by Shen and Wan~\cite[Theorems~1.2 and 6.1, Sections~6.4--6.6]{SW}; Luk and Moschidis~\cite[pp.~1--2, Propositions~1.2--1.4]{LM} highlighted the separation between scaling cost and trapped-surface existence. To drive our lifetime $\mathcal{L}(d)$ to zero at arbitrarily small uniform metric error, we must intercept every escape path from a specific initial emitter (Confinement Section~9 and Appendix~J).

\begin{proposition}[Off-center local implosion at fixed ADM mass]\label{prop:collapse}
Fix a qualifying host $d_h$ from Theorem~\ref{thm:frozen}, a point $z$, and $b_*>0$ with $r_c<|z|-2b_*<|z|+2b_*<a_-$. For every $0<\ell\le A_*' h$, there exist smooth exact vacuum data $d_h^{\rm ins}$ agreeing with $d_h$ outside $\mathcal{K}$ (unchanged ADM mass $M$, center, $S_0^{\rm in}$, and exterior $r>d_+$) such that:
\begin{enumerate}
\item[(i)] The initial slice contains no closed embedded weakly outer trapped surface, while on the static Schwarzschild cylinder $S^{\rm Sch}_{t_{\rm Sch}}$ at areal radius $6M$,
\begin{equation}\label{eq:static_ext}
\begin{gathered}
r_A(S^{\rm Sch}_{t_{\rm Sch}})=6M,\quad m_H(S^{\rm Sch}_{t_{\rm Sch}})=M,\\
\Delta\tau_{\rm stat}(0,t_{\rm Sch})=c_0 t_{\rm Sch}
\end{gathered}
\end{equation}
holds identically for $0\le t_{\rm Sch}<r_*(6M)-r_*(d_+)$.
\item[(ii)] Every future causal curve from the initial event $z$ meets a compact spacelike three-ball $B_*$ bounded by a strictly future trapped sphere $S_*$ on scale $O(\ell M)$ before reaching the shell, preventing signaling to $\mathscr{I}^+$ and forcing $\mathcal{L}(d_h^{\rm ins})=0$.
\item[(iii)] For fixed seed parameters and $0<p\le h$, $0<\ell\le A_*' h$,
\begin{equation}\label{eq:scaling_cost}
D_{p,k}(d_h^{\rm ins},d_h)\asymp\sqrt{\ell}\bigl[1+(p/\ell)^k\bigr].
\end{equation}
Taking the seed's far bend large, its internal scale $q_*$ small, and then $\ell\to 0$ at fixed $d_h$ drives both $D_{0,0}(d_h^{\rm ins},d_h)$ and $\|\Delta\Gamma\|_{C^0}+\|\Delta\Gamma\|_{H^s}+\|\Delta K\|_{H^{s-1}}$ ($1\le s<3/2$) to zero.
\end{enumerate}
\end{proposition}

The seed (Appendix~J) starts from a spatially flat Painlev\'e--Gullstrand massless Vlasov ball with $m=(1-\beta_{\rm seed})^2 m_0(r)$ peaking at $2m_0/r=1$ at $r=1$ (bent to constant Schwarzschild time at large $L\gg 2m_\infty$), where $\theta_+(0)=2\beta_{\rm seed}>0$ focuses via $p_r=\rho/3$ to $\theta_+(4\beta_{\rm seed})=-10\beta_{\rm seed}/3+O(\beta_{\rm seed}^2)<0$ well before central light reaches $r=1$. Passing to a doubled-ball vacuum realization at scale $q_*$, a Schauder fixed-point map on Bessel potential spaces $H^{s,6}$ ($s=0,-1/6$) using short-chord $W^{-1,6}$ bounds~\cite[Proposition~36.2]{III} transfers strict expansion signs to $S_*$, and a contact argument rules out initial closed embedded weakly outer trapped surfaces. Rescaling $(\Gamma^\ell,K^\ell)(x)=(\Gamma^*((x-z)/\ell),\ell^{-1}K^*((x-z)/\ell))$ into $B(z,b_*)$ and compensating its $O(\ell)$ tail in $\mathcal{D}'=\{r_c<r<d_+\}\setminus\overline{B(z,b_*)}$ via Lemma~\ref{lem:diff} proves~\eqref{eq:scaling_cost} (Fig.~\ref{fig:geon_geometry}, right). Setting $\ell\propto p$ yields $C_*\sqrt{p}$ in~\eqref{eq:Rpk}; the scaling gain ends at $s=3/2$, and restricting perturbations or emitters to the occupied shell removes this failure mode.

Conversely, keeping the identical initial mass profile $m_i(r)=m(r)$, spatial metric, ADM mass $M$, and tube $R=6M$ while redirecting wave vectors into a smooth narrow outgoing cone of fixed width $\sigma>0$ resolving an outgoing Vaidya pulse with $u_i(R)=0$, $u_i'=-(1-2m_i/r)^{-1}$, $\mu(u_i(r))=m_i(r)$, and $m_i(r_{1/2})=M/2$ yields genuine radiative exit (Confinement Section~10 and Appendix~O).

\begin{proposition}[Half-mass leakage with continued visibility]\label{prop:leakage}
For small fixed $\sigma>0$ and sufficiently small dyadic $h$, the cross-polarized outgoing vacuum realization agrees with the circulating host in initial ADM mass $M$ and limiting spatial metric, lies at $O(1)$ derivative distance from it due to nonzero initial radial current $j_r$, keeps cuts $S_t$ untrapped and nearly round with full interior escape through half-mass crossing, and fails the mass test at
\begin{equation}\label{eq:L_out}
\begin{aligned}
\mathcal{L}_{\rm out}&=\int_0^{u_i(r_{1/2})}\sqrt{1-\frac{2\mu(u)}{R}}\,du\\
&\quad+M\bigl[O(\sigma^2)+O_\sigma(h^{\alpha_{\rm out}})\bigr],
\end{aligned}
\end{equation}
for some $\alpha_{\rm out}>0$.
\end{proposition}

Assigning all trace weight to the odd cross polarization relative to each ray's orbital plane and refining~\cite[Lemma~34.12]{III} to that parallel line forces $V_{nn}=\tr(P_S V)=(V P_S\xi)_n=0$, annihilating both leading null-expansion symbols even during $O(1)$ wave transit across $R=6M$ (Appendix~O.3).

Both controls leave the circulating shell's intrinsic instability undecided: Proposition~\ref{prop:collapse} places a fresh implosion in the core, and Proposition~\ref{prop:leakage} alters the initial current at $O(1)$. Theorem~\ref{thm:resolved} instead perturbs only higher directional moments inside the shell at identical initial stress.

\section{Radial Spectrum, Finite-Width Clock Correction, and Trial Verification}\label{sec:spectrum}

The lifetime law~\eqref{eq:thm3_lifetime} rests on a unique simple unstable radial mode of the detached kinetic shell whose leading finite-thickness correction can be derived analytically and tested numerically (Appendices~L and I).

\subsection{Variational radial spectrum and codimension-one gap}\label{subsec:var_spectrum}

In units with $r_{\rm in}=1$, view $f_*=k/2=8\pi^2\int J^3 f_{\rm full}\,dJ$ as a positive measure of occupied impact-parameter levels $w=(J/E_c)^2-1\ge w_i$, specifically $\epsilon^{-3/2}d\Xi(s)$ at $w=2\epsilon s$ for~\eqref{eq:k_eq}. Set $x_m=m/r$, $F=1-2x_m=D^{-2}$, $P=4\pi r^2 p_r$, $W=4\pi r^2(\rho+p_r)$, and $G=rA_\infty'/A_\infty=(x_m+P)/F$. Writing level areal displacements as $\xi_i=rA_\infty\eta_i$ with kinetic weights $d\mu_i=D^3 A_\infty r^2 W_i\,dr$ (summing to $d\mu=r^3 d(DA_\infty)$), Hamiltonian transport of the rapidity edges $p_{r,\pm}/J=D\sinh(Y_i\pm y_i)/r$ linearizes to a self-adjoint variational problem (Appendix~L2): the squared exterior growth rate $\kappa_\infty^2$ is the supremum of $\mathcal{Q}_L[\eta]/\sum_i\int\eta_i^2\,d\mu_i$, where
\begin{equation}\label{eq:L0}
\begin{aligned}
\mathcal{Q}_L[\eta]=\sum_i\int\Bigl[&V\eta_i^2-F A_\infty^2 u_i^2(\partial_*\eta_i)^2\\
&-3W A_\infty^2 r^{-2}(\eta_i-\bar{\eta})^2\Bigr]\,d\mu_i,
\end{aligned}
\end{equation}
with level-boundary radial speed $u_i$, local $W_i$-mean $\bar{\eta}$, compression derivative $\partial_*\eta_i=\eta_i'+(W/(rF))(\eta_i-\bar{\eta})$, and drive $V=(A_\infty^2/r^2)(FG^2+2x_m+4P)$. Central and exterior rates convert exactly via
\begin{equation}\label{eq:clock_conv}
\alpha_c=\frac{1}{1+Z_c},\qquad \frac{1}{M\kappa_c}=\frac{\alpha_c}{M\kappa_\infty},
\end{equation}
where $Z_c=\alpha_c^{-1}-1$ and $\kappa_c=\lambda$.

Conjugating by $\eta_i=r^\nu\psi_i$ with $\nu=2/3$ reweights the measure to $r^{4/3}d\mu_i$, keeps the compression square, shifts the slip coefficient $3$ to $3+\frac{2}{3}(u_i^2+\overline{u^2})$, and transforms the drive to
\begin{equation}\label{eq:V_trans}
\begin{aligned}
V_{2/3,i}=\frac{A_\infty^2}{r^2}\Bigl[&FG^2+2x_m+4P\\
&+\tfrac{2}{3}\bigl\{3FH+F(G+\tfrac{2}{3}-2H)u_i^2+W\overline{u^2}\bigr\}\Bigr],
\end{aligned}
\end{equation}
with $H=1-G$. Since $u_i^2=O(\epsilon)$, $W\overline{u^2}=3P+O(\epsilon)$, $A_\infty\sqrt{F}(G+2)=2/3+O(\epsilon)$, and $A_\infty=1/3+O(\epsilon)$, the transformed drive becomes uniform across the shell: $V_{2/3,i}=2/9+O(\epsilon)$. Meanwhile, combining a weighted Poincar\'e inequality on each orbit interval (weights $\sqrt{1-t^2}$ and $(1-t^2)^{3/2}$, uniform down to the elliptic center) with Jensen's inequality and the slip penalty on a central overlap zone gives (Appendix~L4)
\begin{equation}\label{eq:L9}
\inf_b\sum_i\int r^{4/3}|\psi_i-b|^2\,d\mu_i\le C\epsilon\mathcal{P},
\end{equation}
where $\mathcal{P}$ is the sum of the transformed penalties. On the mean-zero complement, the quadratic form is thus at most $-c_1/\epsilon$ times the squared norm. Hence there is a \emph{unique simple} positive radial eigenvalue $\kappa_\infty$, and completing the square against the $O(\epsilon)$ oscillation of $V_{2/3,i}$ shows that the exact maximal squared rate exceeds the common-displacement trial $\eta_i=r^{2/3}$ by at most $O(\epsilon^3)$ as $\epsilon\to 0$.

\subsection{First variation without a moving edge, and the three clocks}\label{subsec:three_clocks}

Because the $r^{2/3}$ trial matches $\kappa_\infty^2$ to $O(\epsilon^3)$, its first variation fixes the exact $O(\epsilon)$ shift in $\kappa_\infty$. Parameterizing the shell by $g=D A_\infty\in[\alpha_c,1]$ with $t_g=gF$ and $Y_g=g(2F+x_m+P)=A_\infty\sqrt{F}(G+2)$ gives $d\mu=r^3\,dg$ and avoids differentiating a moving density edge (Appendix~L5):
\begin{equation}\label{eq:L10}
\begin{gathered}
rY_g'=Y_g+g-3t_g,\qquad r(A_\infty^2)'=2g(Y_g-2t_g),\\
Y_g(1)=2\alpha_c,\qquad Y_g(d)=\tfrac{1}{2}+\tfrac{3}{2}A_\infty(d)^2.
\end{gathered}
\end{equation}
Integrating an infinitesimal radial increment $dr=\epsilon\,dX$ at limiting coordinate $q_g=g(X)$ shifts $\alpha_c$ by $C_q=(q_g-1)(3q_g-1)/(3q_g)<0$ and shifts the constant-trial quotient $M^2 N_0/D_0$ relatively by $-3C_q/4$ (about its limit $32/729$); optimizing the power to $\nu=2/3$ adds $-C_q/2$. Integrating the sum $-5C_q/4$ against $\delta=1-3\alpha_c=-3\int C_q\,dr+o(\epsilon)$ gives a relative shift $+5\delta/12+o(\delta)$ in $M^2\kappa_\infty^2$. Taking the reciprocal square root and applying~\eqref{eq:clock_conv} and $c_0=\sqrt{2/3}$ yields all three clocks:
\begin{equation}\label{eq:three_clocks}
\begin{aligned}
(M\lambda)^{-1}&=\frac{9}{4\sqrt{2}}\!\left(1-\frac{29}{24}\delta+o(\delta)\right),\\
(\alpha_c M\lambda)^{-1}&=\frac{27}{4\sqrt{2}}\!\left(1-\frac{5}{24}\delta+o(\delta)\right),\\
C_\epsilon&=\frac{9\sqrt{3}}{4}\!\left(1-\frac{5}{24}\delta+o(\delta)\right).
\end{aligned}
\end{equation}
Multiplying the exterior clock by $c_0=\sqrt{2/3}$ leaves the $-5\delta/24$ relative correction intact and sets the universal thin-shell tube constant to $9\sqrt{3}/4\approx 3.89711432$, whereas multiplying by $\alpha_c=(1-\delta)/3$ shifts the central-clock coefficient to $-29/24$.

\subsection{Numerical verification of the trial clock}\label{subsec:clock_num}

Appendix~I evaluates the $r^{2/3}$ trial quotient directly on~\eqref{eq:k_eq} over $\epsilon\in[10^{-4},10^{-2}]$. With trial central rate $\lambda_{\rm tr}$ and trial tube coefficient $C_{\rm tr}=\sqrt{2/3}/(\alpha_c M\lambda_{\rm tr})$, define the dimensionless redshift-normalized trial decrement
\begin{equation}\label{eq:R_tr}
R_{\rm tr}=\frac{1-C_{\rm tr}/(9\sqrt{3}/4)}{\delta},\qquad \delta=1-3\alpha_c .
\end{equation}
Two independent integrations control both cancellation in $1-3\alpha_c$ and $1-C_{\rm tr}/(9\sqrt{3}/4)$ and common quadrature error: (i) direct occupation quadrature in rapidity (Appendix~I1, 48- and 96-node Gauss--Legendre with DOP853 and dense exit interpolation in float64); and (ii) level-derivative integration using the transformed drive~\eqref{eq:V_trans} (Appendix~I2, composite Simpson up to 768 panels and fixed-step RK4 up to 8192 steps per unit $X$ in extended precision with Newton exit landing).

Table~\ref{tab:clock_trial} presents the finer direct occupation results of Appendix~I1. Resolution changes between 48 and 96 nodes stay below $4\times 10^{-12}$ in $C_{\rm tr}$ and $2.1\times 10^{-8}$ in $R_{\rm tr}$. At $\epsilon=10^{-4}$, the finest level-measure run (512 panels, 8192 steps per unit $X$) gives $C_{\rm tr}=3.897088539803013$ and $R_{\rm tr}=0.208292126546444$, matching the 96-node occupation values ($3.897088539802993$ and $0.2082921267356665$) to $\le 1.90\times 10^{-10}$ in $R_{\rm tr}$ and converging cleanly toward $5/24=0.20833333\ldots$. We distinguish the numerical trial clock from the exact slope: because $\lambda_{\rm tr}\le\lambda$, $C_{\rm tr}$ upper-bounds the exact linear tube coefficient $C_\epsilon$ with an unevaluated $O(\epsilon^3)$ squared-quotient gap, and~\eqref{eq:three_clocks} applies only after fixing $\epsilon>0$ in Theorem~\ref{thm:resolved}.

\begin{table}[t]
\caption{Finer-resolution direct occupation quadrature (Appendix~I1) for the $r^{2/3}$ trial quotient on~\eqref{eq:k_eq}, with $\delta=1-3\alpha_c$ and $R_{\rm tr}=[1-C_{\rm tr}/(9\sqrt{3}/4)]/\delta\to 5/24=0.20833333\ldots$.}
\label{tab:clock_trial}
\begin{ruledtabular}
\begin{adjustbox}{max width=\columnwidth}
\begin{tabular}{rrrrr}
$\epsilon$ & $\alpha_c$ & $(M\lambda_{\rm tr})^{-1}$ & $C_{\rm tr}$ & $R_{\rm tr}$ \\
\hline
$10^{-2}$ & $0.33226467$ & $1.58485134$ & $3.89456305$ & $0.20419702$ \\
$3\times 10^{-3}$ & $0.33301490$ & $1.58915590$ & $3.89634331$ & $0.20709578$ \\
$10^{-3}$ & $0.33322739$ & $1.59037949$ & $3.89685678$ & $0.20792113$ \\
$3\times 10^{-4}$ & $0.33330157$ & $1.59080710$ & $3.89703700$ & $0.20820970$ \\
$10^{-4}$ & $0.33332275$ & $1.59092921$ & $3.89708854$ & $0.20829213$ \\
\end{tabular}
\end{adjustbox}
\end{ruledtabular}
\end{table}

\section{Reading the Launch Direction and Exact Finite-Gate Calibration}\label{sec:reading}

The conditions $j=0,1,2$ in~\eqref{eq:controls} fix density, radial current, and radial pressure; trace freeness fixes tangential pressure, so all launches in Theorem~\ref{thm:resolved} share identical initial kinetic geometry and stress. Predicting departure requires pulling back the growing component of a later mass redistribution onto the launch slice (Appendices~B and G).

\subsection{Signed growth functional and flat-edge polynomial obstruction}\label{subsec:obstruction_poly}

Split a linearized perturbation of $k_{\rm dyn}$ on $z>0$ into even and odd parts $(\phi,\psi)$. With $U=A_c^2/r^2$, $v=\sqrt{1-U/q}>0$, $\mathcal{D}_k=-qk'(q)>0$, $If=\int_U^1 f\,dq$, $b_*=A_c/D$, $c_{\rm pol}=D^2/(rA_c^2)$, $h_*=1/r+2A_c'/A_c$, $u_D=\delta D/D$, and $L=b_* v\partial_r|_q$, the linearized polar system in the $dr\,dq/(b_*\mathcal{D}_k v)$ Hilbert space reads (Appendix~B2)
\begin{equation}\label{eq:B2}
\begin{aligned}
\phi_t&=-\mathcal{A}\psi,& u_{D,t}&=-\tfrac{1}{2}b_* c_{\rm pol}I\psi,\\
\psi_t&=\mathcal{A}^*\phi-2b_*\mathcal{D}_k v h_* u_D,&&\\
\psi_{tt}&=-\mathcal{H}\psi,&&
\end{aligned}
\end{equation}
where $\mathcal{A}\psi=L\psi-b_* c_{\rm pol}\mathcal{D}_k v^2 I\psi$ and $\mathcal{H}=\mathcal{A}^*\mathcal{A}-b_*^2 c_{\rm pol}\mathcal{D}_k v h_* I$. Setting $\psi=\mathcal{D}_k v D r\,\eta(r,q)$ identifies $-\mathcal{H}$ with the quadratic form~\eqref{eq:L0}, giving one negative eigenvalue $-\lambda^2$ and a nonzero growing mass profile $m_+=-Ie/(2\lambda D A_c)$.

For the unit-norm odd component $e$ of the outward mode $e_+$, $x(t)=\langle e,\psi(t)\rangle$ satisfies $x''=\lambda^2 x$. Since $u_D(0)=0$ when initial density is unchanged, $x'(0)=\langle\mathcal{A}e,\phi(0)\rangle$, giving the signed growing coefficient
\begin{equation}\label{eq:B3}
B(\phi,\psi)=\tfrac{1}{2}\bigl[\langle e,\psi(0)\rangle+\lambda^{-1}\langle\mathcal{A}e,\phi(0)\rangle\bigr].
\end{equation}
To see why no finite set of moments $\mathcal{M}_j[g]=\frac{1}{2}\int Z(z/Z)^j g(r,z)\,dz$ ($0\le j\le l$) fixes either term of~\eqref{eq:B3}, set $F_{\rm ker}=e/(\mathcal{D}_k v)$, $w=1/q$, and $T_{\rm ker}=(1-Uw)(F_{\rm ker}'-c_{\rm pol}Ie)-\frac{1}{2}U'w F_{\rm ker}$, so $\mathcal{A}e=b_*\mathcal{D}_k T_{\rm ker}$ and
\begin{equation}\label{eq:B5}
\begin{aligned}
\lambda^2 F_{\rm ker}&=b_*(b_* T_{\rm ker})'\\
&\quad+b_*^2 c_{\rm pol}\bigl[I(\mathcal{D}_k v T_{\rm ker})+h_* Ie\bigr].
\end{aligned}
\end{equation}
If either term in~\eqref{eq:B3} vanished on all moment-free smooth interior tests, Vandermonde-invertible local bump subtraction would force $F_{\rm ker}$ (and $T_{\rm ker}$) to be polynomial in $w$ with $r$-dependent coefficients (Appendix~B3). Equating powers of $w$ in~\eqref{eq:B5} yields a triangular second-order ODE system whose moment integrals vanish to all orders at the flat edge $r=1$. Its coefficients are therefore smooth up to $r=1$ and match all Taylor jets of the analytic \emph{vacuum} polynomial solution ($D=A_c=1$, $U=r^{-2}$). Setting $s=\sqrt{r^2-w}$ gives $\partial_s^2[(s/r)F_{\rm vac}]=\lambda^2(s/r)F_{\rm vac}$, and oddness at $s=0$ forces
\begin{equation}\label{eq:flat_obstruction}
\frac{F_{\rm vac}(r,w)}{r}=C(w)\frac{\sinh\!\bigl(\lambda\sqrt{r^2-w}\bigr)}{\sqrt{r^2-w}}.
\end{equation}
If $F_{\rm vac}\not\equiv 0$, its ratio at two nearby distinct radii would be rational in $w$, contradicting the disjoint infinite zero lists $w=r^2+\pi^2 j^2/\lambda^2$ ($j\ge 1$). Hence all vacuum jets vanish at $r=1$, forcing $e=0$ by ODE uniqueness. Normalizing one surviving even control $g_E$ and odd control $g_O$ to $B=1$ inside the positive disk yields~\eqref{eq:controls}--\eqref{eq:Bpm}.

\subsection{Vacuum directional instrument and exact finite-gate calibration}\label{subsec:instrument}

On a single exact vacuum datum $(\Gamma,K)$, fix a real positive self-adjoint elliptic weight $\Lambda$ of principal symbol $|\xi|$ in the static chart~\cite[Eq.~(35.2)]{III}, an even annular cutoff $\chi=1$ on the occupied band, and spatial quantization $\Op_h$. With outward radial unit vector $n$, define
\begin{equation}\label{eq:G2_inst}
\begin{aligned}
Z_s&=\tfrac{1}{2}\bigl[\Lambda(\Gamma-\gamma)+2isK\bigr],\\
\mathfrak{M}_h[W]&=\frac{1}{32\pi}\sum_{s=\pm 1}\!\RePart\Bigl\langle Z_s,\\
&\qquad\Op_h\!\bigl[\chi\,W(r,-s\xi_n/|\xi|)/D\bigr]Z_s\Bigr\rangle.
\end{aligned}
\end{equation}
Sheet $s=\pm 1$ selects $\zeta(\nu)=s|\xi|$ and future radial cosine $-s\xi_n/|\xi|=z/Z$, so $\mathfrak{M}_h[W]\to\frac{1}{2}\int Z W k_{\mathbf{a}}\,dr\,dz$ as $h\to 0$. The dual filters and single-datum reading for~\eqref{eq:controls} are
\begin{equation}\label{eq:B_hat}
\begin{gathered}
W_\pm=\frac{g_E}{\frac{1}{2}\int Z g_E^2\,dr\,dz}\pm\frac{g_O}{\frac{1}{2}\int Z g_O^2\,dr\,dz},\\
\widehat{B}_\pm=\mathfrak{M}_h[W_\pm]-\tfrac{1}{2}\int Z W_\pm k\,dr\,dz.
\end{gathered}
\end{equation}
On a wider fixed-density linear space, the exact pullback filter is $\mathcal{W}_\pm(r,z)=A_c^2[T_{\rm ker}/\lambda\pm(z/Z)F_{\rm ker}/b_*]$; a finite list of linear readings determines $B_\pm$ if and only if $B_\pm$ lies in their span (Appendix~G1).

Three distinct levels of equality separate contrasting histories: (1) pointwise kinetic (and weak $h\to 0$) moment agreement through any preassigned $l\ge 2$; (2) \emph{exact finite-$h$ equality} of any finite list of polynomial scalar gates $\mathfrak{M}_h[W_i]$ (Proposition~\ref{prop:exact_gates}); and (3) a common early static limiting history as $\beta\to 0$ with resolved $h$, deferring order-one separation to diverging time.

\begin{proposition}[Exact finite-$h$ calibration of polynomial gates]\label{prop:exact_gates}
Fix a finite list of polynomial-in-cosine scalar gates $\mathfrak{M}_h[W_i]$ from~\eqref{eq:G2_inst} with smooth radial windows whose odd parts are independent on the occupied open layer after discarding exact redundancies, and choose $l$ in~\eqref{eq:controls} at least their maximum degree. On the odd launch $(0,-\beta)$ of Table~\ref{tab:two_fates}, for sufficiently small dyadic $h$ there is an event of positive probability on which exact vacuum data $(\Gamma,K)$ satisfy $\mathfrak{M}_h[W_i^{\rm odd}]=0$ identically while still collapsing to a future trap and dispersing to the past. Reversing to $(\Gamma,-K)$ preserves the entire spatial metric and every full gate reading $\mathfrak{M}_h[W_i]$ identically at finite $h$, yet evolves to complete future dispersion (with a past trap).
\end{proposition}

Reversing $K\mapsto -K$ swaps $Z_\pm$ in~\eqref{eq:G2_inst} identically, leaving even gate parts unchanged and negating odd parts. Choosing interior odd variations $g_j$ dual to an independent odd gate basis, Appendix~G2 pairs each angular column $\psi_j=g_j/(2k_{0,-\beta})$ with a smooth free radial second form $(K_j)^r{}_r=4\pi r\,\delta j_{r,j}$ in the kernel of the leading constraints, applies the paired-column extension of Lemma~\ref{lem:diff} on $|t|\le Lh$, and bounds non-leading rows in $L^2$ at $O(h)$ via Wick pairing and Markov's inequality on a positive-probability event so that $t\mapsto t-(\mathfrak{M}_h[W_i^{\rm odd}](t))_i$ contracts onto an exact zero. This time-reversed exact-gate comparison is distinct from the close-pair distance~\eqref{eq:coupled_dist}.

\section{Kinetic Passage, Conformal Completion, Bondi News, and Proof of Theorem~\ref{thm:resolved}}\label{sec:theorem3_proof}

Proving Theorem~\ref{thm:resolved} tracks a single resolved vacuum development across kinetic departure, global conformal completion or trapping, and Bondi news transfer on the moving null boundary.

\subsection{Affine saddle, pure departures, and growth-interval transfer}\label{subsec:affine_passage}

To control the entire closed kinetic support uniformly in $\epsilon$ across folds, Appendices~A and P adopt a canonical plane on incoming null cones parameterized by central time $V$, affine distance $X$, and affine momentum $h_a=p_X/J>0$:
\begin{equation}\label{eq:A1}
\begin{gathered}
ds^2=-D_{\rm aff}\,dV^2+2\,dV\,dX+r^2\,d\omega^2,\\
H=\tfrac{1}{2}\!\left(D_{\rm aff} h_a+\frac{1}{r^2 h_a}\right),
\end{gathered}
\end{equation}
where $f=k_{\rm dyn}/2$ obeys $f_V+\{f,H\}=0$ and the radial ODEs gain one derivative in velocity differences (Appendix~A1). Let $\mathcal{N}_a=\int f\,dX\,dh_a$, $R_a=\langle X\rangle$, $P_a=\langle h_a\rangle$, and $L_a=\langle(X-X')_+\rangle$. At rest, $DM[f_0]\,\delta f=\alpha_c\int H_0\,\delta f\,dX\,dh_a$; for centered shape $G=\epsilon^{3/2}f/\mathcal{N}_a$ and equilibrium-inverted Casimir $C_\epsilon(G)$, the mass-plus-Casimir functional satisfies a uniform coercivity gap after removing translation (Appendix~A5):
\begin{equation}\label{eq:A15}
\mathcal{A}(G)-\mathcal{A}(G_0)\ge c\|G-G_0\|_2^2+\tfrac{1}{2}\int(E_\epsilon)_+ G,
\end{equation}
with $E_\epsilon=(H_0-1)/\epsilon$. On an enlarged closed disk of bound orbits, the time-one linearized flow is a compact perturbation of isometric free transport;~\eqref{eq:A15} and the macro mass Hessian prove that its exterior spectrum is a single simple eigenvalue $e^\lambda$ (matching $\kappa_c$ on polar cuts), yielding (Appendix~A6)
\begin{equation}\label{eq:A19}
\begin{gathered}
\mathcal{U}(V)=e^{\lambda V}\mathcal{P}+\mathcal{U}_r(V),\\
\|\mathcal{U}_r(V)\|_{C^0\to C^0}\le C_\gamma e^{\gamma V}\qquad (0<\gamma<\lambda).
\end{gathered}
\end{equation}
A block estimate constructs unique smooth past-asymptotic \emph{pure departures} $f^\pm(V)=f_0\circ\mathcal{I}_V^{-1}$ whose closed supports are exactly $\mathcal{I}_V\mathcal{D}_0$ (Appendix~A7).

Appendices~P1--P4 propagate the closed support of $f^\pm$ uniformly in $\epsilon$ across two regimes:
(1) From $V\to-\infty$ to macro displacement $d_{\rm mac}=L_0\epsilon$,~\eqref{eq:A15} bounds $\|G-G_0\|_2+\|G-G_0\|_1\le C d_{\rm mac}/\sqrt{\epsilon}$ and $|d\log(1+(E_\epsilon)_+)/dV|\le C d_{\rm mac}/\epsilon$, confining all orbits to a fixed scaled box.
(2) Across the $O(|\log\epsilon|)$ transit past the saddle of $\mathcal{M}(R_a,P_a)=\frac{\mathcal{N}_a}{2}(P_a+R_a^{-2}P_a^{-1}-\mathcal{N}_a R_a^{-3})$, the mean spread $U_a=O(\epsilon)$ alone cannot restrain faint edge orbits; instead, the instantaneous centered Hamiltonian $\mathcal{B}(x,u)=H(R_a+x,P_a+u)-H(R_a,P_a)-V_0 u+W_0 x$ enjoys a leading source-momentum cancellation between $D_{\rm aff}$ and $r$ via $\langle\dot{u}'\rangle=0$, closing $\sup_{\rm supp}\mathcal{B}+C_1\epsilon\le C_{L_0}\sqrt{\epsilon}(1+|\log\epsilon|)$ up to fixed small macro distance $\zeta_0$. Following the two unstable branches of $\mathcal{M}=M$ reaches two strict tests in inner-radius units (Appendix~P4):
\begin{itemize}
\item \emph{Expansion ($R_a=1.6$).} For $Q=F p_r^{\rm adv}/J$, the separate minima over the closed support obey
\begin{equation}\label{eq:C6}
\frac{r_{\min}}{M}\longrightarrow 3.6>3,\qquad r_{\min}Q_{\min}\longrightarrow 1.59411308>1,
\end{equation}
on an untrapped cone. The exact identity
\begin{equation}\label{eq:P11}
\frac{dQ^2}{dV}=\frac{c_1 F}{r^3}\!\left[3F-1+\int\!\left(1-\frac{Q^2}{Q'^2}\right)d\nu'\right]
\end{equation}
ensures $D_+(\min Q^2)\ge 0$ and bounded $\max Q^2$, giving linear growth $r_{\min}(V)\ge R_i+b_i(V-V_i)$ ($b_i>0$) and complete evacuation.
\item \emph{Contraction ($R_a=0.87$).} The outer support radius approaches $0.87$ with $2M\to 8/9$ and $r_X>0$; the sphere $r=0.88$ lies in an open vacuum collar with $F=1-2m/r\to -1/99<0$, making both future null expansions strictly negative on an open time interval.
\end{itemize}

For a spacelike launch~\eqref{eq:controls} with $|a_E|+|a_O|\le C_0\beta$ ($\beta=|B_\pm|>0$), transferring to a first common advanced cone $V_0$ via $\mathcal{T}(k+g)$ ($L_0=D\mathcal{T}[k]$) proves the exact projection identity $\mathcal{P}L_0 g=e^{\lambda V_0}B(\phi,\psi)E_a$ (Appendix~C1). With $d_t=\beta e^{\lambda t}$ and radial weight $\int W_m m_+\,dr=1$, the vacuum mass readout on polar slices through $d_t\le d_*$ obeys (Appendices~C2 and E2)
\begin{equation}\label{eq:Y_h}
Y_h(t)=B e^{\lambda t}+O(\beta e^{\gamma t}+d_t^2)+O_*(h^\rho),
\end{equation}
where $O_*(h^\rho)$ ($\rho>0$) has slab-dependent constants. Requiring $\sup_{0\le t\le t_*}|Y_h-Y|<\beta^2$ gives relative error $O(\beta^{\eta(1-\gamma/\lambda)}+\beta^{1-\eta}+\beta^{1+\eta})$ at $t=\eta t_\beta$ ($t_\beta=\lambda^{-1}\log(1/\beta)$, $0<\eta<1$), so two readings on one history measure the logarithmic proper-time slope $\lambda\alpha_c/c_0$. Translating $V=t_\beta+s$ selects $f^\pm$, and the transported energy $\mathcal{E}_s=H_0\circ\mathcal{I}_s^{-1}$ yields Hausdorff convergence of the \emph{closed} supports (including arbitrarily faint edge particles), transferring both strict tests~\eqref{eq:C6} and $r=0.88$ at fixed $\epsilon>0$ and small $\beta$.

\subsection{Escaping conformal vertex, vacuum trap, and first-failure clock}\label{subsec:vertex_trap}

\emph{Escaping branch and regular $i^+$.}---Past~\eqref{eq:C6}, every trajectory crosses a large cylinder $r=r_0$ outward once with Kodama energy $w=-e^{-b}p_u$ bounded above and below. In retarded conformal coordinates $g=-Pe^{2b}du^2+2e^b du\,dx+d\omega^2$ ($x=1/r$, $P=x^2 F$), the auxiliary moment $D_o=\pi\int k_o f\,dw\,dl$ ($k_o=J^2/(w+S)$) satisfies (Appendix~D2)
\begin{equation}\label{eq:D2}
(D_o)_x=e^{-b}(C_o)_u+\tfrac{1}{2}P_x C_o-b_x(D_o-B_o),
\end{equation}
allowing $b_{xu}=-4\pi x^3(C_o)_u$ to be integrated by parts in $x$ without losing a transverse gas derivative. Together with trace-free scalar curvature $R(g)=12P/x^2-6(P_x+Pb_x)/x=O(x)$, this bounds Jacobi variations through $x=0$, extends all fields smoothly across $\mathscr{I}^+$ with $dm(u,0)/du_B=-4\pi U_o(u,0)$ and $4\pi\int U_o(u,0)\,du_B=M$, and joins the evacuated flat cavity to a compactified Minkowski hyperboloid closing the entire future at a regular vertex $i^+$ inside one compact slab buffered by a negative-scale cap~\cite[Lemma~12.3, Rg2--Rg3]{I} (Appendix~D3).

Lifting the vacuum data onto this single slab~\cite[Propositions~35.1, 35.4, Theorems~32.1, 32.4]{III} controls the parallel null tractor $(\Omega_h,n_h,s_h)$ in $C^1$. Near $i^+$, $n_h$ stays a coordinate system and $\Omega_h=-n_h^2/(2s_h)$ ($s_h>0$) defines a regular past null cone joining $\mathscr{I}^+$~\cite[Lemma~12.3, Proposition~12.4]{I}. On $\Omega_h>0$, $\Ric(\widehat{g}_h)=0$ exactly, every future null ray hits $\mathscr{I}^+$ transversely with infinite physical affine length, every timelike geodesic is complete by~\cite[Lemma~11.4, Zc3.3]{I}, and the development exhausts the future of the maximal Cauchy development (Appendix~E4).

\emph{Contracting branch and vacuum trapping.}---For $B_\pm<0$, stop a smooth spacelike top just past $r=0.88$ while extending the exterior to include the early $\mathscr{I}^+$ collar. Because $r=0.88$ lies in an empty spacetime collar,~\cite[Lemma~34.12]{III} yields uniform convergence of physical first jets there, so the \emph{same} embedded sphere $r=0.88$ is strictly future trapped in the exact vacuum over an open time interval without surface deformation (Appendix~E3; inside the oscillating shell itself, Appendix~E3 separately builds a two-normal graph correction of size $O(h^2|\log h|^C)$ canceling leading oscillatory expansion errors). By~\cite[Ga3.1--Ga3.4]{I} and Raychaudhuri focusing, no causal curve from this trap reaches anchored $\mathscr{I}^+$, yielding an invisible open interior, a future event horizon, and future null incompleteness by the trapped-surface theorem (Appendix~H3).

\emph{First-failure clock and complete pasts.}---During $d_t\le d_*$, $dT_{\rm ext}/dt=1/\alpha_c+O(d_t)$ gives uniformly for all normal clocks at $R=6M$
\begin{equation}\label{eq:H1}
\frac{m_H}{M}=1+O_*(h^\rho),\qquad
\frac{d\tau_{\rm tube}}{dt}=\frac{c_0}{\alpha_c}+O(d_t)+O_*(h^\rho).
\end{equation}
Compact ray comparison~\cite[Theorem~37.1]{III} certifies escape from every interior event ($r\le R$) through $t_\beta-C_1$ (fixed travel margin $C_1$) while a positive-weight patch makes at least $c_\epsilon t/(2\pi)-O(1)$ circuits. Past $d_*$, evacuation across $R=6M$ (dropping $m_H/M$ to $O_*(h^\rho)$) or arrival at the trap $r=0.88$ takes bounded additional tube time. Integrating~\eqref{eq:H1} along each clock before minimizing (using $\int_0^{t_*}d_t\,dt\le d_*/\lambda$ and integrated clock error $<\beta^2 M$) and replacing $\beta$ by $|\widehat{B}_\pm|$ proves~\eqref{eq:thm3_lifetime} (Appendices~H2--H3). Coupling any finite control list and $\mathbf{a}=0$ via one Gaussian vector with positive block symbol column $(\sqrt{k_{\mathbf{a}}/k})_{\mathbf{a}}$ and separate exact constraint solves gives~\eqref{eq:coupled_dist} (Appendix~E2), and reversing the sign of $K$ on the common physical lift gives the complete pasts of Table~\ref{tab:two_fates}, excluding any past-trapped surface on $(0,-\beta)$ (Appendix~H4).

\subsection{Bondi news on moving cuts, early radiation bound, and total energy}\label{subsec:news}

Because the regular metric first-jet symbol vanishes at $\Omega_h=0$, Appendix~F extracts the vacuum Bondi news $N^h_{AB}$ from the tractor Schouten field $p$~\cite[Eqs.~(32.1)--(32.6)]{III} on the moving null cuts $x=x_h(u_B,\omega)$, whose induced metric $q_h$ is $C^1$-close to the unit round sphere. In Bondi scale $e^\theta\Omega_h$ ($n\theta=s+\ell(n)$, $\theta=0$ on the early cut) with $W=d\theta-\ell$, the Bondi Schouten tensor (half the convention of~\cite[Eqs.~(2.2), (2.39)]{N}) reads
\begin{equation}\label{eq:F3}
\begin{aligned}
P^B&=p-\nabla W+d\theta\otimes d\theta-\ell\otimes\ell\\
&\quad-\tfrac{1}{2}\bigl(|d\theta|^2-|\ell|^2\bigr)g,
\end{aligned}
\end{equation}
and $2P^B|_S$ equals the round metric plus news (up to overall sign). Subtracting the approximate angular one-form $W^{\rm app}_B=-\frac{h}{2}(V_{nB}-(\zeta_B/\zeta_n)V_{nn})$ converts $p^{\rm w}_{AB}=-\frac{i}{2}(\zeta_n V_{AB}-\zeta_B V_{An})$ into the symmetric trace-free screen-isometric row
\begin{equation}\label{eq:F4}
-\tfrac{i}{2}\zeta_n V(\widetilde{E}_A,\widetilde{E}_B),\qquad
\widetilde{E}_A=E_A-\frac{\zeta_A}{\zeta_n}n.
\end{equation}
By the exact trace identity $\tr_{q_h}(a\otimes a-\frac{1}{2}|a|_g^2 g)=-|a_\perp|_g^2$ and vanishing curl of the quadratic terms in~\eqref{eq:F3}, the residual $Y=W|_S-W^{\rm app}$ obeys $\|\Div Y\|_2+\|d_S Y\|_2\le C_* h^\rho$; since $\|DY\|_2^2+\|Y\|_2^2=\|d_S Y\|_2^2+\|\Div Y\|_2^2$ on $S^2$ has no kernel, $\|Y\|_{H^1}=O_*(h^\rho)$ uniformly in cut time, identifying the news with twice~\eqref{eq:F4} in $L^2(S^2)$ up to $O_*(h^\rho)$ (Appendix~F1).

Squaring~\eqref{eq:F4} and averaging over short angular segments of length $h^{1-\eta}$ with graph displacement frozen at the starting point~\cite[Proposition~36.2]{III} yields on any fixed compact regular Bondi band (Appendix~F2)
\begin{equation}\label{eq:F1}
\begin{aligned}
\sup_{u_1,u_2}\biggl|\frac{1}{32\pi}\int_{u_1}^{u_2}\int_{S^2}|N_h|^2\,d\omega\,du_B&\\
{}-4\pi\int_{u_1}^{u_2}U_o(u,0)\,du_B\biggr|&=O_*(h^\rho)M.
\end{aligned}
\end{equation}
Choosing collective departure amplitude $d_{\rm obs}<e^{-\lambda C_1}$ inside the travel margin puts $U_o(u,0)=0$ on the early retarded interval; setting the resolution error in~\eqref{eq:F1} below $\beta^2 M/4$ gives, for $\beta<1/2$ and $|\widehat{B}_\pm|\ge\beta(1-\beta)>\beta/2$,
\begin{equation}\label{eq:early_news}
E_{\rm early}<\frac{\beta^2 M}{4}<M|\widehat{B}_\pm|^2.
\end{equation}
Thus collective growth precedes significant radiative leakage. On the escaping branch, a bounded window around $u_B=t_\beta/\alpha_c+O(M)$ carries more than $(1-\beta^2)M$, and in normal coordinates $d(-1,\omega)$ at $i^+$~\cite[Zc6.3]{I}, the rescaled Coulomb Weyl term decays as $O_h(d^3)$, the Bondi shear stays bounded, and the news derivative decays as $O_h(d^5)$~\cite[Eqs.~(2.32), (2.37)]{N}; the late Bondi translation charge~\cite[Eqs.~(5.34), (5.44)]{N} therefore tends to zero, proving total future news energy \emph{exactly $M$} (and likewise incoming energy $M$ at a complete past end; Appendix~F3). On contraction, final black-hole mass, total future radiation, and last Bondi time remain undetermined.

\section{Scope, Open Questions, and Relation to Prior Models}\label{sec:discussion}

\subsection{Parameter order, unresolved forcing, and the open tuned case}\label{subsec:open}

The three main theorems delimit what is settled and what remains open. Theorem~\ref{thm:prescribed} places no universal upper bound on how many crossings a vacuum geon can complete when $h$ follows $T$; Theorem~\ref{thm:frozen} certifies survival of a single frozen draw through $\tau_h=M(c_0-h^\alpha)\sqrt{\log^{\circ 7}(1/h)}$ with thresholds~\eqref{eq:Rpk} whose $p=h$ power gap ($1.53$ versus $1/2$) reflects core implosion rather than shell instability; Theorem~\ref{thm:resolved} resolves both lifetime and global fate in the explicit order
\begin{equation*}
(\epsilon>0,\ l\ge 2)\ \to\ \beta=|B_\pm|>0\ \to\ h=1/N\ \text{small},
\end{equation*}
without yielding unlimited tuning at any single fixed carrier.

In any reduced linear channel $a_j'(s)=\gamma_j a_j+b_j(s)$ ($s=t/M$, $\gamma_j>0$), exact integration $a_j(s)=e^{\gamma_j s}[a_j(0)+\int_0^s e^{-\gamma_j v}b_j(v)\,dv]$ shows that an unresolved residual forcing $b_j=-\gamma_j a_j(0)$ can cancel growth completely or generate it from zero, and a faster mode can lose to a more strongly seeded slower one (Appendix~X3). Deciding an unbiased or finely tuned preparation (near $a_E=-a_O$, or an unperturbed frozen host $d_h$ beyond $\tau_h$) therefore requires controlling the later projected forcing or proving a direct loss bound. Nor do standard staticity results settle permanent binding: exact spherical vacuum with regular center has zero mass, and a globally stationary smooth one-ended vacuum with no inner boundary has zero Komar and ADM mass by Stokes' theorem; under the periodic or two-sided nonradiating hypotheses of Alexakis and Schlue~\cite[Definition~1.4, Theorems~1.2--1.3, pp.~8--9]{AS}, stationarity near infinity still leaves an inner boundary in Stokes' identity, and an integrable positive Bondi luminosity can leave a positive mass. Whether even one permanently bound, regular, visible finite-wavelength vacuum geon exists remains open.

\subsection{Comparison with surface models, kinetic studies, and finite-radius diagnostics}\label{subsec:comparisons}

\emph{Zero-thickness membranes and surface fluids.}---For a zero-thickness membrane with tangential pressure, Yang, Bonga, and Pan~\cite[pp.~3--8, Eq.~(19)]{YBP} found eikonal warping rates diverging with angular wavenumber. For a spherical barotropic surface fluid, Pitre, Schneider, and Poisson~\cite[Phys. Rev. D \textbf{113}, 124055 (2026); Figs.~1 and 7, Eqs.~(2.1)--(2.8), (7.2), (7.6)--(7.9), (10.37b), (10.46)--(10.47), (10.56)]{PSP} found a growing even-parity mode for every sampled $\ell\ge 2$, compactness, and adiabatic index $\Gamma$, plus a growing Newtonian branch. Reconstructing their Newtonian limit (Appendix~X4) reveals a printed sign discrepancy in the tangential coefficient~\cite[Eq.~(10.37b), p.~124055-32; arXiv v1 p.~39]{PSP}: with $L=\ell(\ell+1)$ and $d=2\ell+1$, $(h,j)''+\mathcal{A}(h,j)=0$ has $\mathcal{A}_{22}=+(L/4)(\Gamma-4/d)$ ($+9/5$ rather than $-9/5$ at $\ell=2,\Gamma=2$) and
\begin{equation}\label{eq:PSP_det}
\det\mathcal{A}=-\frac{L(\ell-1)}{16d}\bigl[(\ell+2)(2\ell-3)\Gamma-4(\ell-2)\bigr],
\end{equation}
yielding $q^2-2q-3/5=0$ and growth $\sqrt{\sqrt{8/5}-1}\simeq 0.515$ at $\ell=2,\Gamma=2$ (replacing printed Eqs.~(7.6) and~(10.46) on pp.~124055-21 and~124055-33, which give two positive roots $1\pm\sqrt{2/5}$, and matching~\cite[Eqs.~(7.8)--(7.9), (10.47), and Fig.~1]{PSP}). Independently of that sign correction, zero-thickness surface laws omit finite-thickness crossing-orbit dispersion; Theorem~\ref{thm:resolved} decides two fates via the radial mode without ranking all nonspherical vacuum instabilities.

\emph{Isotropic thin-shell separatrix and finite-radius shear balance.}---A spherical zero-thickness isotropic photon shell ($p=\mu/2$; Appendix~X2) obeys $\sqrt{1+\dot{R}^2}=MR/C+C/(2R^2)$ with equilibrium $R_0=9M/4$, $C_0=2R_0^2/3$, and proper-time exponent $\sqrt{2}/R_0$. Perturbing $C=C_0(1-\delta_{\rm sh})$ at fixed $R_0$ gives opposite exits with $6M$ clock coefficient $3\sqrt{2/3}\,R_0/(\sqrt{2}M)=9\sqrt{3}/4$ per $\log(1/|\dot{R}(0)|)$, matching the thin limit of~\eqref{eq:three_clocks}, alongside a permanent separatrix, but with zero news and a quadratic velocity parameter $\delta_{\rm sh}$ distinct from $\delta=1-3\alpha_c$. Separately, on area-preserving mean-curvature-flow tubes ($\tr K_{\rm surf}=0$, $H=\tr P_{\rm surf}>0$; cf.\ Bray, Hayward, Mars, and Simon~\cite[Eq.~(4), Section~2]{HV}), choosing speed $f=rH/2$ yields the exact nonlinear vacuum balance (Appendix~X1)
\begin{equation}\label{eq:X1_balance}
-\dot{m}_H=\frac{r^2}{128\pi}\int_S H^2\bigl(|\sigma_-|^2-|\sigma_+|^2\bigr)\,dA.
\end{equation}
Because the two squared shears can cancel and distorted flat cuts have negative Hawking mass by Gauss--Bonnet, our proof relies instead on marked tube readouts and the asymptotic Bondi flux~\eqref{eq:F1}.

\emph{Kinetic and averaged studies.}---The radial Ritz spectra of Gundlach~\cite[Eqs.~(87)--(95), (136), p.~12]{G2} and the central-clock numerical critical lifetimes of Akbarian and Choptuik~\cite[Section~V A--B, Eq.~(69), Tables~II--IV]{AC} treat purely kinetic spherical data; static lower compactness bounds~\cite[Corollary~5.4, question~(3), p.~14]{AR} probe equilibrium rigidity rather than dynamics; Perry and Cooperstock~\cite[pp.~3, 27--29]{PC} analyze slow-modulation failure in time-averaged electromagnetic geons; and~\cite[introduction, p.~1]{IV} fixes an incoming profile in self-similar collapse.

Complete proofs of all results above appear in the Technical Supplement in self-contained, locally numbered parts: technical statements, Confinement and Appendices~T, J, and O (confinement and controls), Appendix~L (radial spectrum), Appendices~A--P and B--C (affine saddle and spacelike launch), Appendix~D and Appendices~E--H (conformal completion, vacuum fate, news, and calibration), Appendix~I (trial-clock quadratures), and Appendix~X (additional diagnostics and comparisons).

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25917404/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25917404}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations and to the numerical experiments. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}